\documentclass{amsart}
\usepackage[a4paper,margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype,xcolor,xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={CRT Is All You Need? Two Further Proofs of Erdős Problem 69},pdfauthor={C. M. Hong}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}

\newcommand{\cD}{\mathcal D}

\title[Two further proofs of Erd\H{o}s Problem 69]{CRT Is All You Need?\\Two Further Proofs of Erd\H{o}s Problem 69}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{21 December 2026}
\begin{document}
\begin{abstract}
We give two further proofs of the irrationality of $\sum_p1/(2^p-1)$
using the Chinese remainder theorem. The first uses exchanges of prime
factors to produce at least $2^{k-O((\log k)^2)}$ distinct binary words
of length $k$. The second uses modular inversion to bound gaps between
occurrences of any prescribed word, even for arbitrary prime signs.
For each fixed $k$ and all sufficiently large $X$, every $k$-bit word
occurs at least $X^{0.99}$ times among the $\lceil X^{1-c_k}\rceil$
starts from $X$, where $c_k>0$ and $\log(1/c_k)\sim k\log k$.
We also obtain a bound for growing word lengths.
\end{abstract}
\maketitle
\section{Two ways to count binary words}
A normal binary expansion contains each fixed word with the expected
limiting frequency. This allows long intervals in which a particular
word never appears. We ask how long such an interval can be for
\[
 S_\varepsilon=\sum_{p\ {\rm prime}}\frac{\varepsilon_p}{2^p-1},
 \qquad \varepsilon_p\in\{-1,1\}.
\]
Write $S$ for the all-positive sum. A start $m$ refers to digits
$m+1,m+2,\ldots$ of the fractional part, using terminating zeros at dyadic
points. For a word $w$ of length $k$ and binary value $a$, write
\[
 A_w(X,H)=\#\{X\le m<X+H:\ \{2^m S_\varepsilon\}
                       \in[a2^{-k},(a+1)2^{-k})\}.
\]
Starts and window lengths are integers, and overlaps count. Logarithms
are natural unless a base is shown.

\subsection*{Earlier work}
In 1948 Paul Erd\H{o}s \cite[p.~66]{E48} asked whether
\[
 S=\sum_{n\ge1}\frac{\omega(n)}{2^n}
   =\sum_{p\ {\rm prime}}\frac1{2^p-1}
\]
is irrational, where $\omega(n)$ counts the distinct prime divisors
of $n$ \cite[p.~212]{E57}. The question remained open for 77 years.
Pratt \cite{Pratt} proved irrationality under a quantitative prime
tuples conjecture. In December 2025 Tao and Ter\"av\"ainen
\cite[Theorem~1.3]{TT} gave the first unconditional proof. They
combined binary tails in an alternating sum over a cube of primes
to cancel the initial terms. To control the contribution of large
prime factors, they used a quantitative two-point correlation
estimate for multiplicative functions \cite[Theorem~3.1 and \S5]{TT}.

In November 2026 twinheterodox proved signed irrationality
\cite[Theorem~1(i)]{signed} and then an elementary criterion for
periodic prime weights \cite[Theorem~3]{base} which includes this case.
Ringer's additive criterion \cite[Theorem~7.3 and Appendix~F.8]{R}
gives binary normality for all the sums $S_\varepsilon$. Indeed
$\sum_{p\mid n}\varepsilon_p$ is additive, takes values $\pm1$ on
prime powers, and all primes are active. Our question concerns the location of words inside a specified
window. Neither irrationality nor global normality alone supplies the
power saving in Theorem~\ref{gap}.

Hong \cite{det} used the Chinese remainder theorem (CRT) to construct
a determinant of binary tails. Rationality would force that determinant
to be divisible by a power of two larger than its absolute value,
although its columns make it nonsingular.

Here we give two further proofs. In Section~\ref{exchange}, exchanging
prime factors between labels allows a short description of the offsets
shared by many starts. This yields a lower bound for the number of
distinct words in the positive sum. In Section~\ref{inversion} we use
the same modular inversion as in \cite{det} to keep one projection
injective. We then prescribe a grid of values and count occurrences
of each word in a given interval, for arbitrary signs. Neither proof
requires the determinant estimate.

\subsection*{Binary tails}
Set $F(n)=\sum_{p\mid n}\varepsilon_p$. Geometric expansion gives
\[
 x_m=\{2^m S_\varepsilon\}\equiv\sum_{j\ge1}2^{-j}F(m+j)\pmod1 .
\]
Even for positive signs $F(6)=2$, so the coefficients cannot be read
as digits. Working modulo one accounts for carries from the right.

Each proof uses its own local parameters.

\section{Proof by prime exchanges}\label{exchange}
In this section all signs are positive, so $F=\omega$. Write $P(k)$ for the number of distinct values of
$\lfloor2^k x_m\rfloor$ as $m$ varies. Shared offsets also appear
in Ringer \cite[Appendix~F.1]{R}. We use exchanges of prime factors to
bound the number of offsets that need to be recorded.

\begin{theorem}[Counting binary words]\label{direct}
There are absolute constants $C_1,C_2>0$ such that for every
sufficiently large integer $k$, at least $2^{k-C_1(\log k)^2}$
different $k$-bit words occur among the first
$\lceil\exp(\exp(C_2 k^3))\rceil$ binary digits of $S$.
\end{theorem}

Theorem~\ref{gap} gives all $2^k$ words sooner. The point of this
weaker estimate is its direct proof of irrationality for $S$.
It makes $P(k)$ unbounded, whereas a rational of denominator $q$
has $P(k)\le q$. The nonnegative counts in Steps~3 and~4 use positive
signs.
\subsection*{Proof of Theorem~\ref{direct}. The idea}
We try to prescribe one of $2^k$ equally spaced points on the
circle by forcing prime divisors of $m+j$. This also changes other
terms of the sum. To control the cost, we choose many starts at
once. Most of the unknown contributions will be shared among
several starts. A few contributions belong to just one start each.
We use those to prescribe the points.

For example, take $n=88$ and divide by $15$ and $21$.
The starts are $\lfloor88/15\rfloor=5$ and $\lfloor88/21\rfloor=4$.
The identity
\[
              15(5+2)=105=21(4+1)
\]
makes the two positions share an offset $105-88=17$. Replacing
the factor $5$ of $15$ by the factor $7$ of $5+2$ gives $21$.
For a larger common factor take $n=1138$. Now the same offset
$17$ gives $15(75+2)=1155=21(54+1)$. The factor $11$ appears in
both $77$ and $55$, so its contribution can be recorded once.

\subsection*{Step 1. Arrange shared and unique offsets}
Take $k$ large and $y=2^k$. Split $(k^5,y]$ into intervals
$(u,2u]$, clipping the last one. Discard bins containing fewer
than $2k$ primes. Let $\mathcal B$ be the primes in the remaining
bins. The discarded reciprocal sum is $O(k^2/k^5)$, so by Mertens
\[
 \theta=\prod_{p\in\mathcal B}(1-1/p)\asymp(\log k)/k.
\]
A label $d$ is the product of exactly $k$ primes chosen from each
retained bin, with no repetition. Thus $\log d=O(k^3)$. Of the
dyadic intervals $[D,2D)$ take one containing the largest number
$M$ of labels. Denote these labels by $\cD$. Together with the two
neighboring intervals there are at most $3M$ labels. Exchanging
one factor for another from its own bin stays within this larger set.

Choose a uniform residue $s$ modulo $Q=(\prod_{p\le y}p)^2$.
For any positive $n\equiv s\bmod Q$ set
\[
 m_d=\lfloor n/d\rfloor,\qquad t(d,j)=dj-(s\bmod d),\qquad
 d(m_d+j)=n+t(d,j).
\]
For each row $d$ consider $1\le j\le4k$. Small prime divisors
$p\le y$ of $m_d+j$ are fixed by $s$, since $dp\mid Q$.
Larger prime divisors are exactly those of $n+t(d,j)$ above $y$.
For fixed $d$, the residues $m_d\bmod p$ for $p\le y$ are
independent and uniform under this choice of $s$, since $Q/d$
is a multiple of their product.

Call a position free if no prime in $\mathcal B$ divides $m_d+j$.
Its offset is unique. Indeed, an equality with a different row $d'$
would give $d'/\gcd(d,d')\mid m_d+j$, and that quotient contains
a prime from $\mathcal B$. In a row the number of free positions
in $k<j\le2k$ has mean $k\theta$ and variance at most $k\theta$.
Two such positions are simultaneously free with probability
$\prod_{p\in\mathcal B}(1-2/p)\le\theta^2$, since their distance is
smaller than every such prime. The expected fraction of rows
with no free position there is therefore at most $1/(k\theta)=o(1)$.

Let $R$ be the set of distinct offsets through $4k$. The chance
that no prime of $\mathcal B$ outside the factors of $d$ divides
$m_d+j$ is $\theta\prod_{p\mid d}(1-1/p)^{-1}\ll\theta$,
since $d$ has $O(k^2)$ prime factors exceeding $k^5$.
Otherwise let $q$ be such a divisor. Each of the $k$ factors $p$
of $d$ in its bin gives a different label $d'=dq/p$ dividing
$n+t(d,j)$. The corresponding position
$j'=(n+t(d,j))/d'-\lfloor n/d'\rfloor$ lies between $1$ and $8k+1$.
Thus each offset admitting an exchange uses at least $k+1$ places
in an enlarged array of at most $3M(8k+1)$ places. It follows that
\[
               \E|R|\ll M+Mk\theta\ll M\log k .
\]
By Markov's inequality we can fix $s$ with $|R|\ll M\log k$
and with at least $M/2$ rows having a free position in the desired
range. Keep these $G\ge M/2$ rows and choose one such $j_d$ per row.

\subsection*{Step 2. Prescribe one grid point independently in each row}
Assign to each retained row $2^{2k}$ distinct auxiliary primes
in $[e^{k^4},e^{2k^4}]$, using disjoint groups. Chebyshev's bounds
supply enough, since $M\le2D=\exp(O(k^3))$. Every auxiliary
prime exceeds every offset through position $k^5$.

Choose any integers $0\le a_d<2^k$. In row $d$ use
$a_d2^{j_d-k}<2^{2k}$ of its primes, in a fixed order, to impose
$n\equiv-t(d,j_d)\bmod p$. For every unused prime impose
$n\equiv0\bmod p$. The auxiliary primes then contribute exactly
$a_d/2^k$ in row $d$ through position $k^5$. Indeed, all offsets
are positive, the chosen offset is unique through $4k$, and
for $j>4k$ we have $t(d',j)>4kD>t(d,j_d)$ for every retained $d'$.
The Chinese remainder theorem combines the instructions with
$n\equiv s\bmod Q$ in one residue class modulo
\[
 W=Q\prod_{p\ {\rm auxiliary}}p,\qquad
                  \log W\le\exp(O(k^3)).
\]
The size bound follows from $\log Q\le2y\log y$ and the use of $G2^{2k}$ primes, each with logarithm at most $2k^4$. The modulus is the same for all choices. Take the representative
$n_0$ in $[0,W)$ and put $n=n_0+uW$ with $1\le u\le W$ uniform.

\subsection*{Step 3. Count what the other primes can change}
For $t\in R$ let $Z_t$ count the primes dividing $n+t$ that do not
divide $W$. For every fixed choice of grid
points we have $\E Z_t\ll k^3$. Each $p\le W$ with $p\nmid W$ divides $n+t$
with probability at most $1/p+1/W$, since it selects one residue
class for $u$ modulo $p$. The sum is
$O(1+\log\log W)$ by Mertens. There are at most two prime divisors
above $W$, since $n+t<W^3$. The same bound holds at each offset
through $k^5$.

For each retained row the exact tail therefore satisfies
\[
 x_{m_d}\equiv C_d+\frac{a_d}{2^k}
          +\sum_{j=1}^{4k}2^{-j}Z_{t(d,j)}+E_d\pmod1 .
\]
Here $C_d$ is the fixed contribution of primes up to $y$ through
$k^5$. The nonnegative error $E_d$ contains the unprescribed
large primes after $4k$ and the entire sum after $k^5$. Thus
\[
 \E E_d\ll k^3 2^{-4k}
       +2^{-k^5}(\log W+k^5)=o(2^{-2k}),
\]
where the second term follows from $\omega(m_d+j)\le\log_2(2W^2+j)$.
We can choose one lift $u$ for which
\[
 \sum_{t\in R} Z_t\ll |R| k^3,\qquad
 \#\{d:E_d\ge2^{-k}\}\le G/k .
\]
Indeed the first condition fails with probability at most $1/3$
for a suitable implied constant. The second fails with probability
$o(1)$ by Markov's inequality. No independence between rows is needed.

\subsection*{Step 4. Recover the choices}
By stars and bars, the number of possible vectors $(Z_t)_{t\in R}$
is at most
\[
 \binom{\lfloor C|R|k^3\rfloor+|R|}{|R|}
 \le [e(Ck^3+1)]^{|R|}=2^{O(G(\log k)^2)},
\]
since $|R|\ll G\log k$. Fix that vector and mark the exceptional rows.
The constants $C_d$ were fixed before we chose the inputs.
In a remaining row, knowledge of the $k$-bit word specifies an arc
of length $2^{-k}$ containing $x_{m_d}$. Subtract the known terms
and allow for $0\le E_d<2^{-k}$. The resulting arc has length
at most $2\cdot2^{-k}$ and contains at most three grid points.
Hence at most three choices of $a_d$ remain.

There were $2^{kG}$ input vectors. We can describe each by its
count vector, exceptional set, all observed words, the choice
among at most three possibilities per good row, and the original
$k$ bits on each exceptional row. Thus
\[
 2^{kG}\le
  2^{O(G(\log k)^2)}\,2^G\,P(k)^G\,3^G\,2^{k(G/k)}.
\]
Taking logarithms and dividing by $G$ gives
$\log_2 P(k)\ge k-O((\log k)^2)$. The same count works with $P(k)$
restricted to words starting after at most $2W^2$ digits, since
$n<2W^2$ for every input. The modulus $W$ is common to all inputs
and $2W^2+k\le\exp(\exp(C_2 k^3))$ for a suitable absolute $C_2$.
This proves Theorem~\ref{direct}. \hfill$\square$

\subsection*{What the count leaves open}
The CRT allows us to choose a progression for each prescribed vector.
It supplies no estimate of the proportion of all starts that fall in
those progressions. The distinction matters even for a sequence
containing every word. Concatenate all words of length $n$, followed
by $2^{3n}$ zeros, for $n=1,2,\ldots$. Every word occurs and the
frequency of ones tends to zero.

\section{Proof by modular inversion}\label{inversion}
We now allow arbitrary signs.
For $k\ge1$ define
\[
 K=4k+32,\qquad t=k+\lceil4\log_2 K\rceil+10,\qquad
 N=\prod_{i=1}^t p_i,\qquad c_k=(300N)^{-1},
\]
where $p_1,\ldots,p_t$ are the first $t$ primes strictly above $K$.
We have $t\le K$,
$2^{K+2}\le N$ (use $K^t\le N$ and $\log_2K>5$), and
$\log_2 N\le2K^2$ by Bertrand's postulate. By the prime number theorem
$p_t=O(k\log k)$ as $k\to\infty$, so $\log(1/c_k)\sim k\log k$.

\begin{theorem}[Word counts in short windows]\label{gap}
There is an absolute $C_*>0$ such that for every sufficiently large $X$,
writing $L=\log X$, the following holds simultaneously for all signs,
all words of lengths $k\ge1$ with $N\le\sqrt L/(\log L)^3$, and all
$\lceil X^{1-c_k}\rceil\le H\le X$.
\begin{equation}\label{count}
 A_w(X,H)\ \ge\ \max\left\{X^{0.99},\,
 X\left(\frac H X\right)^{2N}\exp(-C_*N^2\log N)\right\}.
\end{equation}
\end{theorem}

For fixed $k$ the gaps starting near $X$ are therefore $O_k(X^{1-c_k})$.
The second bound improves as the window grows. For instance, for fixed
$u>0$ and $H=\lceil X/(\log X)^u\rceil$ it gives
$A_w(X,H)\gg_k X/(\log X)^{2Nu}$.
These are lower bounds on counts. They do not give the expected
frequency $2^{-k}$ throughout the stated range.

\begin{corollary}[Erd\H{o}s Problem 69 and its signed form]\label{irr}
Every $k$-bit word occurs within the first $\exp(\exp(O(k\log k)))$
digits as $k\to\infty$, uniformly in the signs. In particular,
$S_\varepsilon$ is irrational.
\end{corollary}
\begin{proof}
Take $X=\lceil\exp(N^3)\rceil$. The size condition on $N$ holds for
large $k$, and all words occur within $2X+k$ digits. For a rational
number with denominator $q$, the fractional parts after multiplication
by $2^m$ take at most $q$ values. This is impossible when $2^k>q$.
\end{proof}

We return to $F(n)=\sum_{p\mid n}\varepsilon_p$ and use the notation of
Theorem~\ref{gap}. We construct $N$ starts together. At each of the
first $K$ depths many rows will share one integer shift. At depth $K+1$
we need a different shift for every row. This projection problem is
related to arithmetic Kakeya constructions \cite{GR}.

\subsection{How to keep one projection intact}
Let $0\le x<N$ index the rows. Let $r_x$ be the representative in
$[0,N)$ of the coordinatewise inverse of $x$ modulo the $p_i$,
with $0$ mapped to $0$ in each coordinate. Thus $x\mapsto r_x$
is a permutation. For $1\le h\le K$ we have
\begin{equation}\label{inverse}
 \#\{r_x-hx:0\le x<N\}\le(h+1)N e^3 2^{-t}.
\end{equation}
Indeed modulo $p_i$ the nonzero arguments $z$ and $-1/(hz)$ give
the same value of $z^{-1}-hz$. This involution has at most two
fixed points, so including zero there are at most $(p_i+3)/2$
images. Multiply by CRT, using $\prod(1+3/p_i)\le\exp(3t/K)\le e^3$.
The integer outputs have range of width less than $(h+1)N$.
At $h=0$ there is no loss. This last fact allows one prescribed
contribution in every row.

\subsection{Placing the rows inside the interval}
Write $\delta=2^{-k}$, $B=2^{K+1}$, $J=\lceil4\log_2 L\rceil$ and
$A=(2N)!$. We have $J>K+1$ for large $X$ since $2^{K+2}\le N\le\sqrt L$.
For an integer $C$ to be fixed shortly put
\[
 d_x=1+A(C+x),\qquad e_x=A((K+1)x-r_x),\qquad
 s_x(j)=jd_x-e_x=jd_0+A(r_x-(K+1-j)x).
\]
The labels $d_x$ have no prime divisor up to $2N$. They are pairwise
coprime since a common prime factor would divide $x-y$ for distinct
indices $x,y$. The shifts at depth $K+1$ are distinct.

\paragraph{Choosing $C$ without a cost depending on $\log X$.}
Choose $2BN\le N^2$ distinct auxiliary primes in $(N^8,N^{10}]$,
possible by Chebyshev's bounds. Choose $C$ among the $N^8$ consecutive
integers starting at $\lceil100NX/H\rceil$. At each auxiliary prime
we exclude $C$ for which some $d_x$ vanishes or two shifts at
\emph{different} depths $1\le j,j'\le N$ coincide modulo that prime.
Each condition excludes at most one candidate, since the slope is $A$
or $(j-j')A$ and the prime exceeds $N^8$. At most $N^2(N+N^4)<N^8$
candidates are excluded. Fix a remaining $C$. At depth $K+1$ the
differences $A(r_x-r_y)$ are also nonzero modulo every auxiliary prime
for distinct rows. Thus each prescribed position is isolated through
depth $N$, independently of the size of $J$.

Impose $n\equiv e_x\pmod{d_x^2}$ and put $m_x=(n-e_x)/d_x$.
For $n\in\mathcal J=[d_0(X+H/3),d_0(X+2H/3)]$ satisfying these
congruences, every $m_x$ lies in $[X,X+H)$. Indeed
\[
 |m_x-n/d_0|\le(2XN+(K+2)N)/C <H/3
\]
for large $X$. Since $d_x\mid m_x$ and every prime dividing $d_x$
exceeds $K$, at early depths $1\le j\le K$ we have
$F(m_x+j)=F(n+s_x(j))-F(d_x)$.
At \emph{all} depths the contribution to $F(m_x+j)$ from primes
dividing $\prod_y d_y$ is fixed. For such a prime $p$ either
$p\mid d_x$ and $m_x\equiv0\pmod p$, or $d_x$ is invertible modulo $p$
and $n\bmod p$ fixes $m_x\bmod p$.

For fixed signs the vector of early contributions
$a_x=\sum_{j=1}^K2^{-j}F(m_x+j)\pmod1$ belongs to a fixed list
$\mathcal A$. Record $F(n+s)$ modulo $2^j$ once per different
shift at depth $j$. By \eqref{inverse},
\begin{equation}\label{list}
 \log|\mathcal A|\le(\log 2)(K+1)Ne^3 2^{-t}K(K+1)/2
 \le N\delta/256.
\end{equation}
This bound holds even if the early vector depends on every later choice.

\subsection{Planting a uniform grid}
Assign $2B$ auxiliary primes to each row. Retain $B$ of like sign
in each row, ignoring the others. For any $z_x\in\{0,\ldots,B-1\}$
choose the first $b_x$ retained primes of the row, where $0\le b_x<B$
and their common sign times $b_x$ is $z_x$ modulo $B$.
At each chosen prime impose $n\equiv-s_x(K+1)$, and at every other
retained prime use a fixed residue avoiding all negative shifts through
depth $N$. There are at most $N^2$ forbidden residues per prime.
By isolation and $n+s_x(j)=d_x(m_x+j)$, the retained primes contribute
exactly $z_x/B$ modulo one to depths $K<j\le\min(N,J)$.
The cost of their possible return at depths $j>N$ is at most
$NB2^{-N}$ per row.

Let $W$ be the product of all $d_x^2$ and all retained primes. It is
independent of the grid choices. Since $C\ll N^8 X/H$ and
$\log A=O(N\log N)$, we have
\begin{equation}\label{gapcost}
 \log W\le 2N\log(X/H)+O(N^2\log N)\le L/150+o(L).
\end{equation}
Indeed each $\log d_x$ is at most $\log(X/H)+O(N\log N)$ and
the $NB$ primes contribute at most $10NB\log N$ in total.
The size condition gives $N^2\log N=o(L)$ uniformly.
Choose the $z_x$ independently and uniformly. In the resulting CRT
class modulo $W$, take a uniform lift among its first
$T=\lfloor d_0H/(3W)\rfloor$ integers in $\mathcal J$.
Since $d_0H\ge X$, we have $T\ge X^{0.992}$ for large $X$.
For each fixed row the $B^N T$ choices give distinct $m_x$.
Indeed distinct vectors change a retained prime's residue, and for
fixed $x$ the map from $n$ to $m_x$ is injective.

\subsection{Controlling the other prime divisors}
The following elementary sieve is included to justify the dependence
on $k$. Write $V=10^7 N^2$ and $Z_b=X^{1/(V2^b)}$ for $b\ge0$.
At primes $p\nmid W$ in $(Z_{b+1},Z_b]$ observe all hits
\[
 p\mid n+s_x(K+i),\quad 0\le x<N,\quad
 1\le i\le\min(b+1,J-K).
\]
A hit is marked by the residue of $n$ modulo $p$ so that repeated
shifts cause no difficulty. The model uses one independent uniform
residue at each prime, shared by all its tests.
\begin{lemma}\label{sieve}
Conditionally on any grid vector, the total variation distance between
the observations and the model is at most $4e^{-N^2}+X^{-1/2}$
for all sufficiently large $X$.
\end{lemma}
\begin{proof}
Only $O(\log L)$ bands with $Z_b\ge2$ matter. Each prime has at most
$N(b+1)$ possible marks. In the model the expected number of marked
primes in a band is at most $4N(b+1)$, since
$\sum_{\sqrt y<p\le y}1/p\le4$. Indeed
$\sum_{p\le y}(\log p)/p\le2\log y$ follows by counting prime
factors of $\lfloor y\rfloor!$ and using $\lfloor y/p\rfloor\ge y/(2p)$.
For any prescribed set of marked primes, its inclusion probability
differs in the two laws by at most $1/T$, by CRT on the lift index.
Inconsistent marks have zero probability in both.

For the actual set $E_b$ of marked primes of a band, put
$l_b=\lceil1000N^2(b+1)^2\rceil$. Approximate its point mass by
\[
 D_b=\sum_{\substack{C'\subseteq E_b\\ |C'|<l_b}}
       \sum_{D\subseteq C'}(-1)^{|C'|-|D|}\delta_D .
\]
Its error in sum of absolute masses is at most
$R_b=(1+3^{l_b})\binom{|E_b|}{l_b}$.
Indeed the expansion is exact by inversion if $|E_b|<l_b$.
Otherwise cover every smaller subset by at least one $l_b$-subset
and sum the masses there. Expanding the tensor product as exact
masses plus errors bounds its error by $\prod_b(1+R_b)-1$.
In the model, independence across primes gives
\[
 \E R_b\le(1+3^{l_b})\frac{(4N(b+1))^{l_b}}{l_b!}
          \le e^{-N^2(b+1)^2}.
\]
Thus the expected tensor error in the model is at most $2e^{-N^2}$.

For either the tensor product of the $D_b$ or the scalar product
$\prod_b(1+R_b)$, the sum of absolute coefficients of inclusion tests
is at most
\[
 \prod_{b:Z_b\ge2}[10(1+N(b+1)Z_b)]^{l_b}\le X^{1/10}.
\]
The first bound counts choices of marked subsets and their masses.
The logarithm is at most $L\sum_b l_b/(V2^b)+O(N^2(\log L)^4)$,
where $\sum_{b\ge0}(b+1)^2/2^b=12$ and $N^2(\log L)^4\le L/(\log L)^2=o(L)$.
Transferring both expectations costs at most $2X^{1/10}/T$.
The triangle inequality gives the claim.
\end{proof}

\subsection{Reading the words}
For row $x$ let $b'_x$ be the weighted contribution at depths
$K<j\le J$ of primes dividing $\prod_y d_y$ and of the observed
primes. The former contribution is fixed by the alignment congruences.
For $p\nmid W$, testing $p\mid m_x+j$ is equivalent to testing
$p\mid n+s_x(j)$, so the latter contribution is determined by the marks.
Hence
\[
 x_{m_x}\equiv a_x+z_x/B+b'_x+E_x\pmod1.
\]
Here $\E |E_x|\le 20K^2 2^{-K}$ uniformly in the grid choices for
large $X$. In fact, at depth $K+i$ the observed primes outside $W$
are exactly those up to $Z_{i-1}$. For a divisibility test at any prime outside
$W$ the hit probability is at most $1/p+1/T$. For $p\le T$ the
$1/T$ errors sum to at most one, and $T\le X$ since $W\ge d_0^2$. At most one prime
above $T$ can divide $m_x+K+i<T^2$. Thus the expected number of
omitted factors is at most $2+4(\log_2 V+i+1)$, by splitting
$(Z_{i-1},X]$ into successive square-root bands. Weighted summation
costs at most $2^{-K}(14+4\log_2 V)$.
For $N<j\le J$ we also charge the possible return of retained
primes, at most $NB2^{-N}\le 2^{-K}$. Beyond $J$ the entire tail
is $O(2^{-J}(L+J))=o(2^{-K})$ since $2^K\le\sqrt L$.
Use $\log_2 V\le24+4K^2$ to obtain the asserted estimate.

Fix a word and shrink its interval by $\delta/8$ on each end.
In the independent model condition on $b'$, which is independent of
the grid vector. For any fixed $a\in\mathcal A$ the fraction of rows
with $a_x+z_x/B+b'_x$ in this inner half-open interval has mean
$3\delta/4$, since the interval length is a multiple of $1/B$.
The row indicators are independent. The multiplicative Chernoff bound
makes the probability of fewer than $N\delta/2$ hits at most
$\exp(-N\delta/24)$. By \eqref{list} the lower bound on hits holds simultaneously for
all $a$ except on a set of probability at most $\exp(-N\delta/30)$.
By Lemma~\ref{sieve}, applied conditionally and then averaged, the
total failure probability in the actual law is less than $1/10$.
This uniformity over the list is essential since the actual $a$
can depend on the grid and the remaining primes.

By Markov's inequality the expected fraction with
$|E_x|\ge\delta/8$ is at most
$160K^2 2^{-K}/\delta\le\delta/64$ for $K=4k+32$.
All other inner hits give actual occurrences. The expected fraction
of actual hits therefore exceeds $\delta/4$. Some fixed row has
hit probability at least $\delta/4$, giving at least
$\delta B^N T/4\ge T$ distinct starts by injectivity within that row.
In particular $A_w(X,H)\ge X^{0.99}$. Also $T\ge X/(6W)$, so
\eqref{gapcost} gives the other bound in \eqref{count}.
This proves Theorem~\ref{gap}.
\hfill$\square$

\section{Growing words and the size of the saving}
\begin{corollary}\label{range}
Fix $0<\alpha<1$ and $0<\gamma<\min(1/2,1-\alpha)$. Put
$H=\lceil X\exp(-(\log X)^\alpha)\rceil$. For every sufficiently large
$X$, every word of length at most
\[
 \left\lfloor\gamma\frac{\log\log X}{\log\log\log X}\right\rfloor
\]
occurs at least $X^{1-o(1)}$ times among these $H$ starts from $X$,
uniformly in the signs and the word.
\end{corollary}
\begin{proof}
Use Theorem~\ref{gap} at the displayed length. Then
$N=L^{\gamma+o(1)}\le\sqrt L/(\log L)^3$ and
$c_kL=L^{1-\gamma+o(1)}> L^\alpha$.
Thus $H$ is admissible. The loss in the logarithm of the second
bound in \eqref{count} is at most
\[
 2NL^\alpha+C_*N^2\log N
 = L^{\gamma+\alpha+o(1)}+L^{2\gamma+o(1)}=o(L).
\]
Extend shorter words on the right to the stated length.
\end{proof}
For a fixed word, the conclusion means that for each $\eta>0$ one
eventually has at least $X^{1-\eta}$ occurrences. Even a count
of this logarithmic order can be $o(H)$.

\noindent\textit{A small projection example.}
For the projection calculation alone take $K=4$ and
$N=5\cdot7\cdot11=385$. The following counts illustrate the
asymmetry between depth $K+1$ and the preceding depths. The
small parameters are only for illustration.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$h=K+1-j$ & 0 & 1 & 2 & 3 & 4\\
\midrule
Distinct values of $r_x-hx$ modulo $N$ &385&45&63&75&45\\
Distinct integer values of $r_x-hx$ &385&75&160&206&176\\
\bottomrule
\end{tabular}
\end{center}
The accompanying programs verify these counts, the grid congruences in a reduced example, and
the numerical inequalities in the proof for $1\le k\le1000$.
The large-$X$ estimates rest on the arguments above.

\subsection*{Scale of the estimate}
For $k=10$ the formula in Section~\ref{inversion} gives $K=72$,
$t=45$ and $c_{10}\simeq3.05\cdot10^{-104}$. Even the necessary condition $\log X\ge N^2$ for the theorem to apply is prohibitive. The result concerns the asymptotic
dependence on word length. It gives neither an explicit starting
threshold nor the expected frequency on the entire interval.

\subsection*{Relation to earlier methods}
The alignment of several dilations goes back to the argument of
Tao and Ter\"av\"ainen \cite[\S5]{TT}. For simultaneous congruences
and the recovery of prescribed bits see \cite[\S4]{base} and
\cite[\S\S4.3,7.2]{variation}. The role of inversion here is to keep every
choice at one depth while bounding the entire list of early values.
The sieve then permits a count in a specified window. This argument
does not use a normality theorem.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}